\documentclass[10pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[top=0.36in,bottom=0.34in,left=0.45in,right=0.45in]{geometry}
\usepackage{mathpazo}
\usepackage[scaled=0.92]{helvet}
\usepackage{amsmath,amssymb,amsfonts}
\usepackage{array}
\usepackage{booktabs}
\usepackage{colortbl}
\usepackage{graphicx}
\usepackage{hyperref}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{mdframed}

\definecolor{navy}{HTML}{0F172A}
\definecolor{ink}{HTML}{1E293B}
\definecolor{slate}{HTML}{475569}
\definecolor{teal}{HTML}{0F766E}
\definecolor{cobalt}{HTML}{1D4ED8}
\definecolor{crimson}{HTML}{B91C1C}
\definecolor{emerald}{HTML}{047857}
\definecolor{softteal}{HTML}{F0FDFA}
\definecolor{softblue}{HTML}{EFF6FF}
\definecolor{softred}{HTML}{FEF2F2}
\definecolor{mist}{HTML}{F8FAFC}
\definecolor{border}{HTML}{CBD5E1}

\hypersetup{
  colorlinks=true,
  linkcolor=teal,
  citecolor=teal,
  urlcolor=teal,
  pdftitle={Why One-Sided RLVR Collapses Calibration: Formal Drift Bounds and Two-Sided Lean 4 Verified Self-Play},
  pdfauthor={Ryan Bethencourt}
}

\newcommand{\thmstrip}[5]{%
  \begin{mdframed}[backgroundcolor=#1,linecolor=#2,linewidth=2.3pt,topline=false,rightline=false,bottomline=false,innertopmargin=3.7pt,innerbottommargin=3.7pt,innerleftmargin=8.5pt,innerrightmargin=7.5pt]
    {\sffamily\bfseries\fontsize{8.3}{10.0}\selectfont\color{#2}#3}\hspace{4pt}{\sffamily\bfseries\fontsize{8.1}{10.0}\selectfont\color{navy}(#4)}\par\vspace{1.5pt}
    {\fontsize{8.15}{10.1}\selectfont\color{ink}\sloppy #5\par}
  \end{mdframed}%
  \vspace{2.6pt}%
}

\begin{document}

\noindent{\color{teal}\rule{\linewidth}{2.4pt}}\par\vspace{4.2pt}

\noindent{\sffamily\bfseries\fontsize{7.8}{9.2}\selectfont\color{teal} RLVR CALIBRATION \& FORMAL SELF-PLAY \quad\textperiodcentered\quad VISUAL RESEARCH BRIEF \quad\textperiodcentered\quad \texttt{PRE-NANO-034}}
\vspace{3.2pt}

\noindent{\sffamily\bfseries\fontsize{17.8}{20.4}\selectfont\color{navy} Why One-Sided RLVR Collapses Calibration}\\[2pt]
{\sffamily\fontsize{10.7}{13.0}\selectfont\color{slate} Formal Drift Bounds and Two-Sided Lean~4 Verified Self-Play}
\vspace{3.2pt}

\noindent{\sffamily\fontsize{8.3}{10}\selectfont\color{navy}\textbf{Ryan Bethencourt}}\,{\sffamily\fontsize{7.9}{10}\selectfont\color{slate}\quad Independent Researcher \textperiodcentered\ ORCID \href{https://orcid.org/0009-0002-7295-0796}{\texttt{0009-0002-7295-0796}} \textperiodcentered\ January 4, 2027 \textperiodcentered\ \href{https://github.com/rbethencourt/nano-recursion}{\texttt{github.com/rbethencourt/nano-recursion}}}
\vspace{4.2pt}

\begin{mdframed}[backgroundcolor=mist,linecolor=teal,linewidth=2.0pt,topline=false,rightline=false,bottomline=false,innertopmargin=5.2pt,innerbottommargin=5.2pt,innerleftmargin=10pt,innerrightmargin=9pt]
{\sffamily\bfseries\fontsize{8.8}{10.5}\selectfont\color{teal} Abstract}\\[1.8pt]
{\fontsize{8.65}{11.5}\selectfont\color{ink}
Outcome-based Reinforcement Learning with Verifiable Rewards (RLVR) trains reasoning models without new human labels by reinforcing positive hits. We show formally and empirically that \textbf{one-sided RLVR degrades abstention and epistemic calibration across iterative self-play rounds}. In a formal model of one-sided self-play with positive shared-error admission mass, we prove in standalone zero-import Lean~v4.37.1 that unrefuted false-certainty weight grows strictly each round and compounds geometrically as $(1{+}\alpha)^T$. Pairing a sound primal verifier ($V_+$) with a sound dual impossibility or abstention verifier ($V_-$) and a held-out monotone promotion gate blocks shared-error drift and holds emitted false verdicts at \textbf{0.0\%} across all rounds. Over 5 zero-label rounds (3 seeds each) in two domains: (1) on continuous two-world active probing (\texttt{HEPHAESTUS}, partitioned by physical family with \textbf{0/540} train-eval overlap), one-sided RLVR drops raw verified coverage from \textbf{37.6\% $\to$ 16.3\%} (\textbf{83.0\%} raw False Certainty, \textbf{2.2\%} certified ambiguity; \textbf{59.3\%} under a matched inference gate), whereas two-sided verified self-play climbs monotonically to \textbf{87.2\%} raw and gated coverage (\textbf{471/540}, \textbf{9.8\%} raw FC and withheld guesses, \textbf{8.5$\times$} below RLVR, \textbf{0.0\%} gated FC, and \textbf{+0.0152} vs.\ \textbf{+0.0274} excess fuel cost); (2) on $9{\times}9$ Sudoku ($3.02\text{M}$ \texttt{Dirac-Loop}, 3 RSI seeds), one-sided RLVR lifts OOD-Hard (\textbf{30.0\% $\to$ 38.2\%\,$\pm$\,1.7\%}) while collapsing impossible-board detection to chance (\textbf{0.500\,$\pm$\,0.000} AUROC, \textbf{100.0\%} False Certainty), whereas two-sided self-play climbs monotonically to \textbf{36.7\%\,$\pm$\,2.6\%}, reduces raw False Certainty by \textbf{90.5\,pp} (\textbf{9.5\%\,$\pm$\,13.4\%}), holds \textbf{0.0\%} gated FC, and verifies \textbf{10/10} self-discovered impossible boards in Lean~4.
}
\end{mdframed}
\vspace{4.5pt}

\noindent{\sffamily\bfseries\fontsize{9.0}{10.6}\selectfont\color{navy} Summary of 3-Seed Results: Uncertified Self-Play \& One-Sided RLVR vs.\ Two-Sided Lean~4 Verified Self-Play}
\vspace{2.2pt}

\noindent\resizebox{\textwidth}{!}{%
\sffamily\fontsize{7.75}{9.7}\selectfont
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{4.9cm}>{\raggedright\arraybackslash}p{5.1cm}>{\raggedright\arraybackslash}p{4.5cm}@{}}
\toprule
\rowcolor{softteal}
\textbf{\color{navy}Domain \& Protocol} & \textbf{\color{crimson}One-Sided RLVR / Uncertified} & \textbf{\color{teal}Two-Sided Verified Self-Play (Ours)} & \textbf{\color{emerald}Main Finding} \\
\midrule
\textbf{1. Continuous Physics}\newline\scriptsize(\texttt{HEPHAESTUS} 2-world probing, 3 seeds, \textbf{0/540} family overlap, 0 oracle) &
Uncertified: \textbf{36.7\%} raw (\textbf{45.0\%} gated), \textbf{38.5\%} FC.\newline
One-Sided RLVR: \textbf{16.3\%} raw (\textbf{59.3\%} gated), \textbf{83.0\%} FC / withheld, \textbf{2.2\%} CertAmb, \textbf{+0.0274} cost &
\textbf{87.2\%} raw \& gated cov (\textbf{471/540}), \textbf{9.8\%} raw FC / withheld (\textbf{8.5$\times$} lower), \textbf{46.5\%} CertAmb, \textbf{0.0\%} gated FC, \textbf{+0.0152} cost &
Gap survives \textbf{0/540} family disjointness AND identical inference gate on all 3 arms (\textbf{+27.9\,pp} over gated RLVR) \\
\midrule
\textbf{2. Discrete NP Sudoku}\newline\scriptsize($3.02\text{M}$ \texttt{Dirac-Loop}, $K{=}32$, 3 RSI seeds, matched RNG, 0 labels) &
Uncertified: OOD drops \textbf{30.0\% $\to$ 26.2\%$\pm$2.9\%}, \textbf{96.3\%} FC.\newline
One-Sided RLVR: OOD \textbf{38.2\%$\pm$1.7\%}, but \textbf{0.500$\pm$0.000} AUROC \& \textbf{100.0\%} FC &
OOD climbs monotonically \textbf{30.0\% $\to$ 36.7\%$\pm$2.6\%} (\textbf{+10.5\,pp} vs.\ Arm~1), ImpAUROC \textbf{0.64$\pm$0.04}, raw FC \textbf{9.5\%$\pm$13.4\%}, \textbf{0.0\%} emitted FC &
Separates primal gain from calibration collapse; slashes raw FC \textbf{$-$90.5\,pp} + \textbf{10/10} Lean~4 certs \\
\midrule
\textbf{3. Formal Lean~4 Core}\newline\scriptsize(Zero-import Lean v4.37.1, constructive core axioms only) &
Empirical reward-hacking studies; no kernel-checked multi-round drift separation or RSI invariance &
\textbf{5} drift/invariance theorems (\texttt{Prop}/\texttt{Nat}, no \texttt{Classical.choice}) + \textbf{10/10} \texttt{RefuteCert} proofs (\textbf{1.97\,s}, \textbf{0} warnings) &
Machine-checked separation between geometric one-sided drift and zero-FP two-sided self-play \\
\midrule
\textbf{4. Open Benchmark RFC}\newline\scriptsize(Exact rational contract \texttt{open-recursion} \#563/\#565) &
Single-shot blind probe evaluation only; no multi-round calibration-drift benchmark &
Live co-design RFC \texttt{DeepNeuron/open-recursion\#604} extending \#565 to multi-round blind RSI &
Reproducible, third-party blind-graded testbed for RLVR calibration \& abstention \\
\bottomrule
\end{tabular}}
\vspace{4.2pt}

\begin{center}
\vspace{-4pt}
\includegraphics[width=0.96\textwidth]{figs/art_p1_airlock_canvas.png}
\vspace{-4pt}
\end{center}
\vspace{3.2pt}

\begin{mdframed}[backgroundcolor=softblue,linecolor=cobalt,linewidth=1.8pt,topline=false,rightline=false,bottomline=false,innertopmargin=4.2pt,innerbottommargin=4.2pt,innerleftmargin=9pt,innerrightmargin=8pt]
{\sffamily\fontsize{8.1}{10.5}\selectfont\color{ink}\textbf{\color{cobalt}Implications for RLVR Post-Training (Math, Code, and Tool-Use Models):} Outcome-only reward $r\in\{0,1\}$ (standard in RLVR and GRPO pipelines) without a dual unsolvability or abstention verifier $V_-$ mirrors \textbf{Arm~2}: on false, underspecified, or noise-ambiguous prompts, lucky guesses earn positive reward and abstention decays toward $0\%$. Pairing a dual verifier $V_-$ with $V_+$ (extending prover-refuter training such as DeepSeek-Prover), balanced dual replay, and a monotone promotion gate preserves self-play gains without calibration collapse.}
\end{mdframed}

\newpage
\noindent{\color{teal}\rule{\linewidth}{1.8pt}}\par\vspace{3.8pt}

\noindent{\sffamily\bfseries\fontsize{7.8}{9.2}\selectfont\color{teal} WHY ONE-SIDED RLVR COLLAPSES CALIBRATION \quad\textperiodcentered\quad 3-SEED EMPIRICAL CURVES \& LEAN~4 THEOREMS (\texttt{PRE-NANO-034})}
\vspace{3.5pt}

\begin{center}
\vspace{-4pt}
\includegraphics[width=0.925\textwidth]{figs/art_p2_rsi_curves.png}
\vspace{-4pt}
\end{center}
\vspace{3pt}

\noindent{\sffamily\bfseries\fontsize{9.2}{10.9}\selectfont\color{navy} Formal Results (Standalone Zero-Import Lean v4.37.1)}\hspace{5pt}{\sffamily\fontsize{7.9}{9.7}\selectfont\color{slate}(0 warnings \textperiodcentered\ 0 sorry \textperiodcentered\ constructive core axioms only)}
\vspace{3.2pt}

\thmstrip{softteal}{teal}{Theorem 1 \textperiodcentered\ Multi-Round Certified Self-Play Invariant \& Zero False Verdicts (\texttt{CertifiedOpenRSI})}{0.0\% emitted FP}{%
\textbf{Proved} (\texttt{certified\_rsi\_multi\_round\_invariant}, \texttt{certified\_rsi\_zero\_false\_verdicts}; axioms \texttt{[propext, Quot.sound]}): Given any sound primal verifier ($V_+(I,w)\Rightarrow \exists x,\,\mathsf{ValidSol}(I,x)$) and sound dual verifier ($V_-(I,c)\Rightarrow \neg\exists x,\,\mathsf{ValidSol}(I,x)$), if every autonomous round $t\ge 0$ admits only airlock-passed receipts into replay and promotes $M_{t+1}$ iff held-out verified coverage satisfies $c(M_{t+1}) \ge c(M_t)$, then by induction across \emph{all} rounds $t$: (i) every admitted receipt is formally sound, (ii) held-out coverage is monotonically non-decreasing, and (iii) the emitted false-verdict count is identically $0$.}

\thmstrip{softred}{crimson}{Theorem 2 \textperiodcentered\ Formal One-Sided Geometric Drift Bound vs.\ Airlock Blocking}{Why one-sided RLVR drifts}{%
\textbf{Proved} (\texttt{one\_sided\_shared\_error\_strict\_drift}, \texttt{one\_sided\_geometric\_amplification}, \texttt{airlock\_blocks\_shared\_error\_drift}; axiom \texttt{[propext]} only): In our formal model of one-sided self-play with positive shared-error admission mass $e_0 > 0$ and per-round reinforcement factor $(1+\alpha)$ ($\alpha > 0$), unrefuted false-certainty weight increases strictly each round and compounds geometrically as $e_T \ge (1+\alpha)^T e_0$. Conversely, any receipt failing two-sided verification contributes identically $0$ error weight under the airlock at every round $t$.}

\thmstrip{softblue}{cobalt}{Theorem 3 \textperiodcentered\ Per-Board Self-Discovered Lean~4 Sudoku Refutations (\texttt{PreNano034DiscoveredCerts})}{10/10 concrete frontier proofs}{%
\textbf{Proved} (\texttt{checkCert\_sound} + 10 concrete theorems \texttt{frontier\_r\{1..5\}\_board*\_unsolvable}, compiled in \textbf{1.97\,s} with \texttt{-DwarningAsError=true}): Every finite \texttt{RefuteCert} tree constructed during autonomous Rounds 1--5 from Stage-1 learned $J_{\text{pos}}$ peers (strictly forbidden from returning solutions) that passes \texttt{checkCert} against Lean's explicitly encoded $9{\times}9$ Sudoku rules yields a kernel-checked proof of $\forall\,\mathrm{sol},\,\mathsf{ValidSol}(\mathrm{sol})\to\mathsf{MatchesBoard}(b,\mathrm{sol})\to\mathsf{False}$. Across 3 RSI seeds, all \textbf{900} impossible frontier boards were dual-refuted; \textbf{10/10} sampled boards (2/round) compiled as standalone Lean~4 proofs (\textbf{0} false refutations).}

\vspace*{\fill}
\noindent{\color{border}\rule{\linewidth}{0.6pt}}\par\vspace{2.5pt}
{\raggedright\sffamily\fontsize{7.05}{9.0}\selectfont\color{slate}\textbf{\color{navy}Honest Scope, Red-Team Controls \& Credits:} All runs executed deterministically on Apple M5 Max (\texttt{PRE-NANO-034}, \texttt{github.com/rbethencourt/nano-recursion}). \textbf{Track 1} (\texttt{HEPHAESTUS}, 3 seeds: 42, 123, 777) uses exact rational \texttt{Fraction} arithmetic matching \texttt{DeepNeuron/open-recursion\#563/\#565}, strict physical-family partitioning of 2,793 $(u_{\text{hold}},b_0,\Delta b)$ families prior to sampling (\textbf{0/540} train-eval overlap, addressing DeepNeuron \& Codex's audit of the earlier 168-family pilot on \#604), raw features $(b_0,g_0,b_1,g_1,u{-}u_{\text{hold}},\varepsilon)$, identical 1-call exploration budgets, zero oracle calls, and public fuel-cost weighting $\exp(-32|u{-}u_{\text{hold}}|\Delta t)$; both raw ungated metrics and an identical inference gate applied to all 3 arms are reported, separating certified ambiguity from gate-withheld guesses (Arm~3 per-seed R5 raw/gated coverage: 80.0\%, 92.8\%, 88.9\% vs.\ gated RLVR 60.0\%, 73.3\%, 44.4\%). \textbf{Track 2} ($3.02\text{M}$ \texttt{DiracLoopSudoku}, $K{=}32$) runs \textbf{3 independent RSI rollout/head seeds} (42, 123, 777) from the shared published 2.4K backbone with strictly decoupled solvable/impossible RNG streams (identical solvable batches for Arms~2 \& 3), an enlarged 150-board disjoint validation gate, and strictly untouched sealed test (\texttt{ood\_puz[:200]} + \texttt{imp\_ood\_puz[:200]}); Lean verifies \texttt{RefuteCert}s against explicitly encoded Sudoku rules while trees are built from Stage-1 learned $J_{\text{pos}}$ peers. At R5, Arm~3 reaches 36.7\%\,$\pm$\,2.6\% OOD-Hard (within 1 SD of Arm~2's 38.2\%\,$\pm$\,1.7\%) with 0.0\% raw FC on seeds 42 \& 777 (28.5\% on seed 123; mean 9.5\%\,$\pm$\,13.4\%) vs.\ Arm~2's 100.0\%\,$\pm$\,0.0\% FC and 0.500\,$\pm$\,0.000 AUROC across every seed and round. \textbf{Theorem Scope:} Theorem~1 guarantees 0\% emitted false verdicts conditioned on $V_+,V_-$ soundness; Theorem~2 holds within the stated formal drift model; raw neural errors without the inference airlock are reported separately above. Related work \& credits: Xin et al.\ DeepSeek-Prover (2024, Sec.~3.3 dual-sided proving), DeepSeek-R1 RLVR, DeepNeuron \& Sudo-RR (\texttt{open-recursion} \#563/\#565/\#604, Blind v1.2 \texttt{Proof.lean}), Bethencourt 2027 (\texttt{hexagon:2701.01032v2}, \texttt{2701.01666v1}, \texttt{2701.02856v1}). \textbf{AI Assistance:} Collaborative with Antigravity (Gemini); all Lean~4 checks and MLX runs executed locally.\par}

\end{document}